\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Online matching OCRS bounds on trees and vanishing simple graphs},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Online matching OCRS bounds on trees and vanishing simple graphs}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2027-01-03 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: unreviewed.

\textbf{Abstract.} We construct a four-branch online contention resolution scheme for matchings. Under any fixed oblivious order it selects every positive-weight edge of a finite tree with probability 0.384724 conditional on activity. Given
the largest edge probability, an online sampling step extends this to a guarantee of \(0.384724-o(1)\) on simple graphs as that maximum vanishes. We obtain a \(0.386055+o(1)\) upper bound from three levels of a regular tree. For regular
trees of each fixed depth at least three, with whole levels revealed from the leaves up in undisclosed within-level orders, we bound asymptotic selectability between 0.385945 and 0.386055. The proofs use a finite polytope certificate, a
two-stage payoff bound and a separate sixteen-branch construction.

\section{1. Problem and prior work}\label{problem-and-prior-work}

A fractional matching assigns each edge \(e\) of a finite simple graph a number \(x_e\ge0\) with incident sum at most one at every vertex. These degree constraints suffice here, including on graphs with odd cycles. Discard zero coordinates.
Independently across edges, \(X_e\) is Bernoulli with mean \(x_e\). An online contention resolution scheme (OCRS) observes each activity at arrival and irrevocably selects a subset of active edges forming a matching. Its guarantee \(c\)
means \[\adjustbox{max width=\linewidth}{$\displaystyle \Pr(e\text{ selected}\mid X_e=1)\ge c$}\] for every positive coordinate in every allowed order. The order is fixed by an oblivious, non-adaptive adversary before any random outcomes, and future arrivals are undisclosed. We allow
knowledge of the graph and weights. C1 on trees needs only each arriving edge and its weight and activity. The extension to simple graphs also takes \(\varepsilon=\max_e x_e\) as input.

When two endpoints have each spent almost all their incident mass, a rule targeting \(c\) may have left each free with probability close to \(1-c\). If the two outcomes are independent, the available probability is then close to
\((1-c)^2\). The smaller root of \(c=(1-c)^2\) is about 0.381966. A shared random choice changes the product into an average of conditional products. The difficulty is to keep this average high for \textbf{every pair} of possible endpoint
histories, even when the weights are large.

\subsection{Benchmarks and attribution}\label{benchmarks-and-attribution}

\begin{itemize}
\tightlist
\item
  \href{https://arxiv.org/abs/2406.14506v3}{Will Ma, Calum MacRury and Pranav Nuti, \emph{Online Matching and Contention Resolution for Edge Arrivals with Vanishing Probabilities}} (EC 2024, extended version v3, 30 September 2026) give the
  published benchmark \((3-\sqrt5)/2\approx0.381966\) in the vanishing regime. They give a two-level tree upper bound of about 0.392935 under oblivious order and a general upper bound of about 0.389538 even with the order given in advance.
  Their concentration restriction and unrestricted tree bound are distinct.
\item
  \href{https://github.com/joe-butler-23/matching-ocrs-certificates}{joe-butler-23, \emph{Matching OCRS Separation Certificates}} (26 November 2026, unreviewed) already constructs a non-concentrated global-coin scheme, reporting
  0.382673618862 on finite forests and asymptotically on vanishing simple graphs. It gives a counterexample to a step in the v3 tree reduction and an alternative coupling argument. We use a direct pathwise comparison in Section 5. The
  repository quotes 0.38667 on the two-level tree and reports a vanishing bipartite upper bound of about 0.386027.
\item
  \href{https://zenodo.org/records/25268086}{Tomás Correia, Zenodo 25268086} (16 December 2026, unreviewed) reports a ceiling strictly below 0.386 for a family of simple bipartite instances with arbitrarily small coordinates, even for
  disclosed order.
\item
  \href{https://github.com/QinDanan/adversarial-matching-ocrs-upper-bound}{QinDanan, \emph{Adversarial Matching OCRS Upper Bound}} (8 December 2026, unreviewed) concerns finite general graphs with non-vanishing weights. Neither C1 guarantee
  addresses arbitrary weights on cyclic graphs.
\end{itemize}

The lower bound moves the published benchmark by about 0.002758 and the later reported guarantee by about 0.002050. Our tree upper bound lowers the published tree figure by about 0.006880 and the quoted two-level figure by about 0.000615.
Both recent bipartite ceilings are stronger for the broader vanishing problem. If Correia's result holds, combining it with C1 puts that optimum in \([0.384724,0.386)\). The upper endpoint in that comparison is due to Correia.

The literature check through 3 January 2027 covered web search, arXiv, alphaXiv, GitHub and Zenodo for adversarial edge-arrival matching OCRSs, vanishing probabilities and related certificates. To our knowledge the advances are the
four-branch guarantee, the three-level tree ceiling and the regular-tree construction. Priority remains provisional, particularly for unindexed repositories and preprints. The cited numerical comparisons are contextual, and the proofs below
do not depend on their correctness.

\section{2. Tree notation and quantifiers}\label{tree-notation-and-quantifiers}

The rooted tree \(G_d(n)\) has leaves at depth \(d\), with \(n\) children of the root and \(n-1\) children of each other internal vertex. Each edge has weight \(1/n\), where \(n\ge2\). A level consists of all edges with the same child
depth. Level order processes entire levels in decreasing child depth, allowing any permutation within a level. Let \(v_d(n)\) be the supremum over online schemes of their minimum conditional acceptance probability over edges and these
orders. A randomized distribution on orders chosen independently at the outset can test such a worst-order guarantee by averaging. Disclosing the realized permutation to the scheme would change this argument.

\section{3. Main Results}\label{main-results}

\subsection{C1. Four branches and local dependence}\label{c1.-four-branches-and-local-dependence}

For every finite tree, every fractional matching and every fixed oblivious arrival order, a four-branch online scheme accepts each positive-weight edge conditional on activity with probability exactly 0.384724. On simple graphs with \ensuremath{\varepsilon} = max
x\_e supplied as input and \ensuremath{\varepsilon} \ensuremath{\to} 0, its subsampled version guarantees at least (1\ensuremath{-}o(1))\ensuremath{\cdot}0.384724 in every such order.

\subsection{C2. A three-level obstruction}\label{c2.-a-three-level-obstruction}

On three-level regular trees G\ensuremath{_{3}}(n), no online scheme can guarantee selectability above 0.386055 + o(1) against an oblivious order, even when orders are restricted to levels from the leaves up, as n \ensuremath{\to} \ensuremath{\infty}.

\subsection{C3. Regular trees in level order}\label{c3.-regular-trees-in-level-order}

For each fixed d \ensuremath{\ge} 3 on G\_d(n), with arrival restricted to level-by-level order from the leaves, the optimal worst-order selectability has liminf at least 0.385945 and limsup at most 0.386055 as n \ensuremath{\to} \ensuremath{\infty}.

C3 brackets \(\liminf v_d(n)\) and \(\limsup v_d(n)\) without assuming convergence. If all oblivious orders are allowed, C1 and the same upper construction give the wider interval \([0.384724,0.386055]\) for these trees.

\section{4. A deterministic invariant for C1}\label{a-deterministic-invariant-for-c1}

\subsection{The rule}\label{the-rule}

Set \(c=384724/10^6\) and \(q=(13,14,20,353)/400\). Draw one branch \(Z\) with law \(q\) for the whole graph. Track a deterministic vector \(p_v\) at each vertex, initially all ones. For an edge \(uv\) of weight \(h\), write \(p=p_v\),
\(u'=p_u\). Fill demand \(c\) in order \(3,2,1,0\), assigning each branch the smaller of its capacity \(q_kp_k u'_k\) and remaining demand. Write \(r_k\) for the amount assigned and \(a_k=r_k/(q_kp_k u'_k)\), taking \(0/0=0\). Select an
active edge with both endpoints free using an independent coin of probability \(a_Z\). In every branch decrease \textbf{both} endpoint entries by \(h r_k/q_k\), regardless of activity or selection. Unfilled demand would be a failure of the
invariant. We prove it never occurs.

On a tree the pre-arrival histories on the two sides of the current edge use disjoint random inputs conditional on \(Z\). The tracking rule involves no realized decisions. Thus by induction the entries equal the conditional probabilities of
being free, since the unconditional decrement within branch \(k\) is exactly \(h p_k u'_k a_k\). Given activity, the probability of selection is \(\sum_k r_k=c\). On cyclic graphs we will use the same deterministic entries without assuming
this interpretation.

\subsection{Enclosing the possible states}\label{enclosing-the-possible-states}

At incident mass \(t\) already seen, write \(s_m=\sum_{k=m}^3 q_kp_k\), \(Q_m=\sum_{k=m}^3 q_k\), and \(s_4=0\). In particular \(s_0=1-ct\). We use three free coordinates \(s=(s_1,s_2,s_3)\). For \(m=1,2,3\) put
\[\adjustbox{max width=\linewidth}{$\displaystyle D_m(s,u')=\sum_{k=m}^3(s_k-s_{k+1})u'_k.$}\] Greedy priority decreases \(s_m\) by \(h\min(c,D_m)\). Hence \(s_m\ge Q_m-ct\) and, for branch 3, \(p_3\ge a=1-c/q_3\). Define \[\adjustbox{max width=\linewidth}{$\displaystyle t_* = q_3/c-1/a,\qquad
H(t)=\begin{cases}q_3-ct & t\le t_*,\\
(c/a)\exp[-a(t-t_*)] & t>t_*.\end{cases}$}\] Here \(q_3>2c\) and \(0<t_*<1\). The pieces meet with derivative \(-c\). This convex function satisfies \(H'=-\min(c,aH)\). If \(s_3\le H(t)\) and \(u'_3\ge a\), then
\[\adjustbox{max width=\linewidth}{$\displaystyle s'_3\le s_3-h\min(c,a s_3)\le H(t)+hH'(t)\le H(t+h),$}\] since the update is increasing in \(s_3\) for \(h\le1\).

Use the five row vectors \[\adjustbox{max width=\linewidth}{$\displaystyle w_j\in\{(1,0,0),(0,1,0),(0,1,1/2),(1,1/2,0),(1,1/2,1/2)\}$}\] in this order, and \(L_j(s)=w_j\cdot s\). Define \(U_j(0)=L_j(Q_1,Q_2,Q_3)\). On each interval \([i/N,(i+1)/N]\), \(N=1200\), continue linearly with
slope \(\sigma_{ji}\) given in the \href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/verification/k4_slopes.txt}{table}, one row of 1200
consecutive hexadecimal rationals per functional. The slopes are nondecreasing within each row.

Let \(P(t)\) impose \(s_m\ge Q_m-ct\) for \(1\le m\le3\), \(s_3\le H(t)\), \(0\le s_m-s_{m+1}\le q_m\) for \(m=1,2\), and \(L_j(s)\le U_j(t)\) for all five rows. We keep the physical box \(p\in[0,1]^4\) separately. The initial state
satisfies these bounds with \(L_j=U_j(0)\).

\subsection{Finite inequalities and their check}\label{finite-inequalities-and-their-check}

Replace \(H\) at each knot by a rational upper bound, exact on the linear part. On the exponential part evaluate the even Taylor polynomial of degree 24 for \(\exp(-z)\) at \(z=a(t-t_*)\in[0,1]\), multiply by \(c/a\) and round up to a
multiple of \(10^{-30}\). The alternating series bounds the error in the required direction. Write \(E\) for the resulting enlargement of \(P(1)\), and \(T_i\) for the four-dimensional slice in \((s,t)\) that uses the line through the two
enlarged knot values. Convexity of \(H\) ensures containment throughout the slice. The other right sides are affine there.

The \href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/verification/k4.py}{exact checker} establishes the following inequalities. It converts each
terminal tail vector to a probability vector with \(p_k=(s_k-s_{k+1})/q_k\), using \(s_0=1-c\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(E\) is nonempty, its probabilities lie in the physical box with \(p_0\ge0.936\), and for any two such vectors, \[\adjustbox{max width=\linewidth}{$\displaystyle F(p,u')=\sum_k q_kp_k u'_k>c.$}\]
\item
  For \((s,t)\in T_i\) and \(u'\) from \(E\), every row satisfies \[\adjustbox{max width=\linewidth}{$\displaystyle L_j(s)-U_j(t)-R_j(s,u')-\sigma_{ji}<0,\qquad
  R_j(s,u')=\sum_{m=1}^3 w_{jm}\min(c,D_m(s,u')).\tag{1}$}\]
\end{enumerate}

For the first check bilinearity reduces the minimum to vertex pairs. For the second, the left side is convex in each argument separately, since a minimum of affine functions is concave and the weights are nonnegative. Maximizing
successively therefore reduces to pairs of vertices of the two polytopes. All polytopes are bounded by the tail inequalities and the time interval.

To enumerate a slice, rescale its time to \(\theta=Nt-i\in[0,1]\). The 13 spatial normals are constant. At a vertex the active spatial rows must span three dimensions, or a two-sided spatial perturbation is possible at fixed time. Each
independent triple of equalities gives a unique affine line \(s(\theta)\). Clip it by every remaining inequality and the time interval. A vertex on this line must be an endpoint, including collapsed intervals. This also enumerates \(E\) by
using identical right sides at both ends and retaining \(\theta=0\). Integer cross products, common denominators and exact comparisons suffice. Intermediate tail capacities can be capped at \(c\) before adding the next term because all
additions are nonnegative.

There are 14 terminal vertices and 14,424 slice vertices counted across the 1,200 slices. On the enlarged terminal set the minimum pair value is approximately 0.38472598531141 and the minimum \(p_0\) is about 0.93612152. The maximum left
side of (1) is approximately \(-7.1003148\cdot10^{-7}\). All sign tests use exact integers or rationals.

\subsection{Why a terminal comparison suffices}\label{why-a-terminal-comparison-suffices}

Suppose a physical state in \(P(t)\) meets a physical neighbor that dominates a vector from \(E\) coordinatewise, and suppose the demand is filled. The update preserves the physical box since \(r_k\le q_k p_k\) and \(h\le1\). The linear
tail bounds and \(H\) propagate as above. For the five remaining bounds, let \(u'\) be the dominated terminal vector. The actual tail decrements are at least those computed with \(u'\). With \(D=L_j(s)-U_j(t)\le0\), convexity of \(U_j\)
gives \[\adjustbox{max width=\linewidth}{$\displaystyle L_j(s')-U_j(t+h)\le D-h(R_j(s,u')+\sigma_{ji})
\le h(D-R_j(s,u')-\sigma_{ji})\le0.$}\] This covers steps crossing any number of knots.

Now complete \textbf{one} arbitrary physical state in \(P(t)\) by a fictitious edge of weight \(1-t\) to a fresh leaf (skip it at \(t=1\)). The leaf dominates every terminal vector and capacity is \(1-ct>c\), so the conditional propagation
just proved applies without assuming feasibility for two arbitrary states. The resulting state belongs to \(P(1)\subseteq E\) and is coordinatewise no larger in probabilities. Thus each real endpoint dominates a terminal vector.
Monotonicity of \(F\) and the first check give enough capacity on their edge. Applying propagation at both endpoints closes the induction on every graph. This proves the tree part of C1.

\section{5. C1 on vanishing simple graphs}\label{c1-on-vanishing-simple-graphs}

\subsection{Comparing the actual and tracked processes}\label{comparing-the-actual-and-tracked-processes}

Fix a weighted graph of maximum weight \(\eta\), a branch and an order. Suppose the subgraph induced by vertices within distance \(\ell\) of either endpoint of \(e=uv\) is a tree. Root its two sides at \(u,v\) at depth zero. Starting with
parent edge \(e\), recursively retain only child edges arriving earlier than their parent, stopping at depth \(\ell\). For each retained edge \(f\), let \(B_f\) indicate activity and a successful branch coin, drawn even if the edge is
blocked. These variables are independent with means \(b_f=x_f a_k(f)\) because the tracked quantities are deterministic. In particular \(b_f\le\eta\) and incident sums are at most one.

Write \(S_r\) for the indicator that \(r\) is free just before its parent edge. At each interior vertex the identity \[\adjustbox{max width=\linewidth}{$\displaystyle S_r=\prod_{f=rs\text{ to retained children}}(1-B_f S_s)$}\] holds pathwise. The earliest successful attempt from a free
child matches the parent vertex if one exists. This identity does not require independence of boundary events. At depth \(\ell\) put \(S^-_r=0\), \(S^+_r=1\). At smaller depths use the same product with the opposite sign on the children to
define each bound. Empty products are one. The product is decreasing, so \(S^-\le S\le S^+\) on every realization.

Only the bounding variables need to factor. Their child subtrees use disjoint coins. Thus their means \(p^\pm\) obey the alternating product recursion with \(b_f\) in place of \(B_f\). The tracked entry obeys the ordinary product recursion
because each update multiplies it by \(1-b_f p_s\) using the child entry at that time. Its boundary values lie in \([0,1]\), so it lies between the two means as well.

For every interior vertex the lower mean is at least \(\prod_f(1-b_f)\ge m=\exp[-1/(1-\eta)]\) by the logarithm bound. The step immediately above the boundary has Lipschitz constant at most \(\sum b_f\le1\) in the maximum norm. At all
higher steps, putting \(s=\sum b_f\), the gradient's one-norm on the intervening box is at most \[\adjustbox{max width=\linewidth}{$\displaystyle s\exp(-ms)/(1-\eta)\le\exp(-m)/(1-\eta).$}\] Indeed each partial derivative omits just one product factor, at least \(1-\eta\), and
\(s\exp(-ms)\) is increasing for \(0\le s\le1\). This upper bound tends to \(\exp(-1/e)<0.70\) as \(\eta\to0\). Hence the two means differ at either root by at most \(0.70^{\ell-1}\) for small enough \(\eta\). The two \textbf{lower} root
indicators are independent, so the true joint free probability is at least the product of tracked entries minus \(2(0.70)^{\ell-1}\). Multiplying by the branch acceptance probabilities and averaging gives selectability at least
\(c-2(0.70)^{\ell-1}\) on this edge.

\subsection{Producing a tree neighborhood online}\label{producing-a-tree-neighborhood-online}

For sufficiently small input \(\varepsilon\) set \[\adjustbox{max width=\linewidth}{$\displaystyle L=\log(1/\varepsilon),\quad z=1/L,\quad \delta=L^{-1/3},\quad
z'=(1-\delta)z,\quad \ell=\lfloor L/(4\log L)\rfloor.$}\] All logarithms are natural. For the asymptotic claim we may use any feasible rule outside this range. Include each active edge in a sampled graph and include each inactive edge
independently with probability \((x_f/z-x_f)/(1-x_f)\). These are valid probabilities since \(\varepsilon\le z<1\). Sample membership is independent across edges with means \(x_f/z\). Given the whole sampled graph, activities within it are
independent with mean \(z\).

Retain a sampled edge only if both endpoints have fewer than \(\lfloor1/z'\rfloor\) earlier retained edges. The retained graph depends only on membership and order. Independently thin each retained activity with retention probability
\(1-\delta\) and use Section 4 with weights \(z'\) and these thinned indicators. Degree constraints hold deterministically. This procedure uses only information available at arrival.

Condition on a fixed edge \(e\) being sampled. Each endpoint has expected other sampled degree at most \(L\), and the cutoff is at least \((1+\delta/2)L\) for large \(L\). The independent Bernoulli upper-tail bound gives rejection
probability at most \(2\exp(-\delta^2 L/12)=o(1)\), allowing for integer rounding.

Explore from both endpoints in the sampled graph with \(e\) removed, keeping a breadth-first forest rooted at them. If the induced radius-\(\ell\) neighborhood with \(e\) restored has a cycle, a nonforest edge other than \(e\) joins two
discovered vertices. If their roots differ this gives an alternative simple path between the endpoints of length at most \textbf{\(2\ell+1\)}. If the root is the same, there is a stem followed by a simple cycle, together using at most
\(2\ell+1\) edges. The shared path to the branching point is counted once. In either case the last edge closes the walk to a specified vertex. For each choice of root, lengths and closure location, summing the products of the preceding edge
weights costs at most one by the incident bounds, even if walk restrictions are relaxed in this sum. The closing edge costs at most \(\varepsilon\) because the graph is simple. The witness itself has distinct edges other than \(e\), so its
sampling probability uses their product divided by \(z\) for each edge. The union bound is \[\adjustbox{max width=\linewidth}{$\displaystyle O\big((\ell+1)^2\varepsilon z^{-(2\ell+1)}\big)
=O\big((\ell+1)^2 L\sqrt{\varepsilon}\big)=o(1).$}\] Parallel edges invalidate the closing-edge estimate. The multigraph examples in \href{https://github.com/joe-butler-23/matching-ocrs-certificates}{joe-butler-23} drive that work's staircase
scheme below 0.381966, illustrating the scope issue.

Deleting sampled edges cannot create a cycle in the retained neighborhood. Conditional on \(X_e=1\), the edge is sampled and the other memberships have the same law as above. Its independent thinning succeeds with probability \(1-\delta\).
On good samples conditional on that success, the preceding local bound applies with \(\eta=z'\). Multiplication gives at least \((1-o(1))c\), uniformly in the edge and graph. This completes C1.

\section{6. An upper bound from three levels}\label{an-upper-bound-from-three-levels}

\subsection{A weighted test on one star}\label{a-weighted-test-on-one-star}

Consider a fresh center with \(n\) or \(n-1\) children, of which fraction \(y\) are free given the history. Each edge is active with probability \(1/n\). The children are presented in an independent uniform permutation. Use \(M=16\)
consecutive blocks of size \(b=\lfloor(1-\delta)n/M\rfloor\) and a final set of size \(s\) for fixed \(0<\delta<1\). For nonnegative prices \(\lambda_1,\ldots,\lambda_M,w\), pay \(\lambda_j\) for a match in block \(j\) or \(wn/s\) for one
in the final set. Write \[\adjustbox{max width=\linewidth}{$\displaystyle N(\lambda,w)=w+M^{-1}\sum_j\lambda_j.$}\] If the scheme guarantees \(\gamma\) for every edge in every fixed order, the \textbf{unconditional} expected payoff is at least \(\gamma(w+(b/n)\sum_j\lambda_j)\). This
follows by summing the edge guarantees for each permutation before averaging. There is no guarantee conditional on a particular history.

Condition on the history and permutation. Except with probability \(o(1)\) uniformly in the history, every block and the final set has free fraction at most \(y+\rho\) for each fixed \(\rho>0\). Indeed sampling without replacement gives
variance at most the reciprocal of block size, so Chebyshev and a union bound suffice. Given survival to a block with \(m\) available children, a match requires at least one active available edge. Its probability is at most
\(1-(1-1/n)^m\le 1-\exp[-(y+\rho)/M]+O(1/n)\) on this event. The final conditional expected payment is at most \(w(y+\rho)\) by the union bound.

Also allow a bonus \(t\ge0\) times the probability of survival \textbf{to the start} of the final set. With argument \(y\), define \(V(y;\lambda,w,t)=v_0\) by \[\adjustbox{max width=\linewidth}{$\displaystyle v_M=wy+t,\qquad v_{j-1}=v_j+(1-e^{-y/M})(\lambda_j-v_j)_+,\quad j=M,\ldots,1.$}\]
This is an upper bound in the limit. At a block, taking a match replaces a continuation bounded by \(v_j\) with \(\lambda_j\), and the conditional match probability lies between zero and the hit bound. Backward induction therefore gives the
displayed relaxation at \(y+\rho\) up to \(O(1/n)\). Bad permutations have bounded cost for fixed \(\delta\), since \(n/s\) is then bounded. All functions used below are continuous uniformly on bounded domains. We may take \(n\to\infty\),
then \(\rho\downarrow0\) and \(\delta\downarrow0\). Equivalently all averaged inequalities below have an \(o(1)\) error by choosing these parameters to tend to zero sufficiently slowly. No distributional limit of the random free fractions
is required. The recurrence is nondecreasing in \(y\) and in the continuation value.

\subsection{Applying the test twice}\label{applying-the-test-twice}

On \(G_3(n)\) first present the bottom level in any fixed order. Next present the \(n\) middle stars one at a time with independent uniform permutations, then the root star in a fresh uniform permutation. Draw all orders in advance,
independently of activations and the scheme. For middle star \(i\) let \(X_i\) be its free child fraction after the bottom level. Summing bottom-edge guarantees at each child gives \[\adjustbox{max width=\linewidth}{$\displaystyle \frac1n\sum_i\mathbb E X_i\le 1-\gamma(1-1/n).$}\] Let
\(A_i\) indicate survival of center \(i\) after its star, \(Y=\sum_i A_i/n\), and \(y_i=\mathbb E[A_i\mid\mathcal H_{i-1}]\) for the history before star \(i\). Let \(\bar y_i\) condition additionally on that star's permutation. The
differences \(A_i-y_i\) form bounded martingale differences. Azuma--Hoeffding bounds the probability that \(|Y-\sum_i y_i/n|>\eta\) by \(2\exp(-n\eta^2/2)\), even if the scheme shares random decisions across all stars.

Use subscripts \(R\) and \(M\) for the root and middle price lists and their normalizations. The certificate provides a convex increasing function \(\phi(y)=\max_j(a_j+b_j y)\) with ten lines satisfying
\[\adjustbox{max width=\linewidth}{$\displaystyle V(y;\lambda_R,w_R,0)/N_R\le\phi(y)\quad(0\le y\le1). \tag{2}$}\] The root test gives \(\gamma\le\mathbb E\phi(Y)+o(1)\). Since \(\phi\) is Lipschitz, we can replace \(Y\) by the average of \(y_i\) at cost \(o(1)\). Jensen's inequality on
the average and then on the extra conditioning gives \[\adjustbox{max width=\linewidth}{$\displaystyle \gamma\le n^{-1}\sum_i\mathbb E\phi(\bar y_i)+o(1).$}\]

Multiply this by \(\mu>0\) and add the mean middle payoff lower bound \(\gamma N_M-o(1)\). Conditional on the history and the middle permutation, the final survival probability \(\bar y_i\) is bounded above by survival to the final set. For
each line, its contribution can therefore be bounded by adding \(\mu a_j\) and using bonus \(\mu b_j\) in the middle test. This works simultaneously for every line, so \[\adjustbox{max width=\linewidth}{$\displaystyle \gamma\le n^{-1}\sum_i\mathbb E W(X_i)+o(1),\qquad
W(x)=\frac{\max_j\{\mu a_j+V(x;\lambda_M,w_M,\mu b_j)\}}{N_M+\mu}.$}\] The second certified inequality is \[\adjustbox{max width=\linewidth}{$\displaystyle W(x)\le A+Bx\quad(0\le x\le1),\qquad
A=0.322542844075,\quad B=0.103444077243. \tag{3}$}\] Thus \(\gamma\le A+B(1-\gamma)+o(1)\). At \(c_U=0.386055\), the right side without the error is \(0.386051818077953635<c_U\). Since \(B\ge0\) this proves C2. The order distribution only
averages allowed deterministic orders. The proof needs the later random permutations to be unknown during earlier phases.

\subsection{Certificate for (2) and (3)}\label{certificate-for-2-and-3}

The \href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/verification/trees.py}{tree checker} lists the exact two 16-entry price vectors and ten pairs
\((a_j,b_j)\) in order as ROOT, MIDDLE and LINES. It uses \(w_R=2.08993\), \(w_M=0.56825\), \(\mu=2.50106\). All entries are rational decimals, with intercepts already adjusted. On each interval it bounds the left side at the right endpoint
from above and evaluates the right side at the left endpoint. Both sides are nondecreasing. Starting at \([0,1]\) it bisects until this comparison passes, covering the entire domain in 30,972 and 3,924 intervals respectively. In units of
\(10^{-32}\) it rounds the exponent argument upward and uses an odd degree-15 Taylor lower bound on the exponential with directed rounding. The resulting hit probability is an upper bound in \([0,1]\), so rounding each continuation upward
preserves the payoff bound. Normalizations are checked by cross multiplication.

The same upper proof applies to the top three levels of \(G_d(n)\), \(d\ge3\), after any fixed bottom-up prefix. Each bottom child of these three levels still has \(n-1\) downward edges at that level and can be matched at most once. The
same expectation inequality for \(X_i\) follows by summing their unconditional guarantees. All earlier dependence is absorbed into the history.

\section{7. A repeatable availability distribution for C3}\label{a-repeatable-availability-distribution-for-c3}

The lower bound uses the level order to reset available vertices before each new level. Draw a single index \(k\) with probabilities \(q=(715,19,\ldots,19)/1000\) (15 copies of 19). Use \(c_L=0.385945\) and the following target conditional
availabilities \(x\), distinct from edge weights, in units of \(10^{-10}\).

\begin{verbatim}
5676082289 5924857719 6047639742 6180037861
6323373860 6479246560 6649613136 6836902243
7044174959 7275359910 7535607391 7831842398
8173666648 8574910447 9056487912 9652129902
\end{verbatim}

On the bottom level in branch \(k\) give each active edge conditional selection probability \(1-x_k\). At a center that has seen \(j\) children, its survival probability is \(1-j(1-x_k)/n\). Accept when active and free with probability
\((1-x_k)\) divided by this survival probability, valid since \(x_k\ge1/2\). The final survival is at least \(x_k\). Independently mark surviving centers available with probability \(x_k\) divided by their final survival. Unavailable
vertices are simply ignored on their upward edges. The mixture gives \(1-q\cdot x\ge c_L\).

For subsequent levels, assume each child is available with probability \(x_k\) independently conditional on the index. Let \(p_k\) track center survival in branch \(k\), initially one at each star. Allocate demand \(c_L\) greedily in
\textbf{ascending} index order with capacities \(q_k x_k p_k\), and denote the amounts by \(r_k(p)\). If the child is available, the center free and the edge active, use probability \(r_k/(q_k x_k p_k)\) in branch \(k\) (zero at a zero
denominator). The arriving child has a disjoint subtree from all previous children. All coins beyond the shared index are private and the rule ignores other stars' histories. This gives the exact update \[\adjustbox{max width=\linewidth}{$\displaystyle p_k\gets p_k-r_k(p)/(n q_k).$}\] It
remains valid for interleavings of stars within one level. When demand is filled, the mixture gives exactly \(c_L\) conditional on activity.

\subsection{Continuous trajectory and certification}\label{continuous-trajectory-and-certification}

The update is Euler's rule at step \(1/n\) for \(\dot p_k=-r_k(p)/q_k\), with time in \([0,1]\). A branch is saturated when it uses its entire capacity. While the first \(k\) branches are saturated and branch \(k\) takes the remaining
demand, the solution has the form \[\adjustbox{max width=\linewidth}{$\displaystyle p_j(t)=p_j(\tau_j)e^{-x_j(t-\tau_j)}\quad(j<k),\qquad
p_k(t)=1-\frac{c_L t-\sum_{j<k}q_j(1-p_j(t))}{q_k},\qquad
p_j(t)=1\quad(j>k).$}\] Here \(\tau_j\) is the time branch \(j\) became saturated. The middle expression is conservation of the total mass consumed. The next switch occurs at a zero of \[\adjustbox{max width=\linewidth}{$\displaystyle g_k(t)=\sum_{j\le k}q_j x_j p_j(t)-c_L.$}\] At entry to a
new stage the preceding prefix has capacity exactly \(c_L\) (zero for the empty prefix), and its capacity subsequently decreases. Thus the residual demand is nonnegative and nondecreasing, \(p_k\) decreases, and \(g_k\) is strictly
decreasing on the stage, including its continuation for locating the zero. A crossing starts the next branch at one. Positivity of \(p_k\) at a crossing or final time ensures positivity throughout the stage.

The function lower in the \href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/verification/trees.py}{tree checker} encloses each of the first 15
crossing times between opposite certified signs, with bracket width below \(10^{-20}\). The first left endpoint is zero. Subsequent left endpoints are the upper ends of the preceding brackets, where the new prefix still has positive excess.
The checker encloses the survival at the crossing by evaluating at the two endpoints, using monotonicity. Arithmetic uses integer intervals in units of \(10^{-92}\). For \(0\le z\le1\) the alternating sums through degrees 73 and 72 enclose
\(\exp(-z)\) from below and above respectively. At an ambiguous midpoint the previous sign bracket remains valid and must meet the same width check. The last branch still has positive prefix excess at time one. With \(\Phi_k=p_k(1)\) the
checks give \[\adjustbox{max width=\linewidth}{$\displaystyle q\cdot x=0.6140529999707\le1-c_L,\qquad
\min_k(\Phi_k-x_k)>1.5168\cdot10^{-7}.$}\]

\subsection{Returning to finitely many children}\label{returning-to-finitely-many-children}

Total capacity is nonincreasing along the trajectory, so its positive excess at time one bounds the excess from below throughout. The greedy amounts can be defined even for insufficient capacity by filling as much demand as possible. They
are Lipschitz on the unit box as successive minima and positive parts of affine expressions. Both the Euler states and continuous states stay in that box, since \(0\le r_k/q_k\le x_kp_k\). If the vector field has Lipschitz constant \(K\)
and norm at most one in maximum norm, the one-step error from an exact start is at most \(K/(2n^2)\) by integrating the change in the field. Consequently the error after \(j+1\) steps is at most \((1+K/n)\) times the preceding error plus
\(K/(2n^2)\). Iterating from zero gives \(O(1/n)\) uniformly up to \(n\) steps.

For sufficiently large \(n\) the positive capacity margin ensures every discrete demand is met, and after \(n-1\) or \(n\) steps every survival exceeds its target. Thin independently to exactly \(x_k\) using the \textbf{discrete} survival
in the denominator. Conditional independence between different stars follows from disjoint inputs given the branch, and is preserved by this thinning. This proves the required induction between levels. The root needs no subsequent thinning.
Together with Section 6 this gives C3.

\section{8. Limits and reproducibility}\label{limits-and-reproducibility}

A single command in the \href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/online-matching-ocrs-bounds/verification/README.md}{verification guide} checks all finite
inequalities and runs four deliberately invalid variants. These calculations are certificates for the numerical steps. The probability arguments, reduction to vertices, order quantifiers and limiting arguments are analytical. The
calculations do not test priority or formalize the proof.

The general-graph guarantee incurs a loss in the vanishing regime. At arbitrary weights only the tree guarantee is claimed. The sixteen-branch construction uses complete levels, and the upper test relies on hidden future permutations.
Determining how much interleaving changes the regular-tree value remains open here. The study establishes a theoretical performance guarantee. It reports no technological or economic gain.

\end{document}